\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor=blue,citecolor=red,
  urlcolor=purple,filecolor=purple]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\HH}{\mathcal H}
\newcommand{\lgd}{\log_2}
\newcommand{\one}{\mathbf 1}
\newcommand{\floor}[1]{\lfloor #1\rfloor}

\newcommand{\size}[1]{\lVert #1\rVert_1}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\lcm}{lcm}

\allowdisplaybreaks
\hypersetup{pdftitle={Finite Hankel Rank, Orbit Peaks, and Explicit Return Bounds for the Collatz Map},
  pdfauthor={Yakun Wang},
  pdfkeywords={Collatz map, Hankel rank, linear recurrences, orbit peaks,
  eventual periodicity, return times}}
\title{\Large\bfseries\MakeUppercase{Finite Hankel Rank, Orbit Peaks, and}\\
  \MakeUppercase{Explicit Return Bounds for the Collatz Map}}
\author{Yakun Wang\\[-2pt]\small\href{mailto:yakunw19@gmail.com}{\texttt{yakunw19@gmail.com}}}
\date{\small 30 December 2026}
\begin{document}
\maketitle

\begin{abstract}
Motivated by the constructions of the hyperreal and surreal numbers,
we ask what a finite sequence of observations reveals about the
history of a Collatz orbit. We use the divisibility conditions
on the iterates of a single integer to bound unobserved peaks
and to recover the first repetition from a finite recurrence.

Let $n_0=x$ be a positive integer and iterate the shortcut map.
Write $k$ for the central Hankel rank of $n_0,\ldots,n_N$ over
the rationals. If
\[
 N\ge k(k+3)/2,\qquad 2^{N-k+1}>(x+1)3^{k-1},
\]
then the kernel at width $k$ determines the least preperiod $a$ and
the least period $p$ of the entire orbit. The first repetition
occurs at time $a+p\le2^k$. We have $a<k$ and, for $m=k-a$,
\[
 \log p\le 8\sqrt{\sqrt{2m}\log(2m)}.
\]
The key to this bound is that the difference between a positive
cycle and any of its nontrivial shifts retains the full period.

A second recovery test uses either of two weighted parity words.
For arbitrarily large $d$ we construct starting integers for
which the weighted odd word has rank $d$ at every length from
$2d$ through $d(d+4)/8-2$ and rank $d+1$ at the next length.

Suppose we observe the orbit from time zero. For a fixed integer
$b\ge1$, let each gap contain at least $b$ steps and at most $b$
odd inputs. If the observed states have central Hankel rank $r$, then
$n_j+1\le (x+1)^3\,2^{20br}$ at every time up to the last
observation, including all intervening times. The gaps may be
arbitrarily long and the characteristic roots are unrestricted.

Lean~4 proofs cover all 25 numbered results. Only the polynomial
bound for weighted periods at sufficiently large degree uses an
external theorem of Bondareva, Luchin and Salikhov on linear forms
in logarithms.%
\footnote{See \texttt{hankel-rank} in \url{https://github.com/wyakun/collatz-papers}.}

\end{abstract}

\section{What a finite recurrence can tell us}\label{sec:intro}

The shortcut orbit of $3$ begins
\[
 3,\ 5,\ 8,\ 4,\ 2,\ 1,\ 2,\ 1,\ 2,\ 1,\ldots .
\]
An observer recording just the odd states sees $3,5,1,1,1,\ldots$.
The largest state is missing. The first five observations give a
Hankel matrix
\[
 \begin{pmatrix}3&5&1\\5&1&1\\1&1&1\end{pmatrix}
\]
of determinant $-16$. What bound on the missing peak follows from
the rank alone, once the start and the sampling rule are known?
With consecutive observations we can ask a different question.
When does a recurrence fitted to a finite prefix determine the
first repetition, even if we do not look for equal pairs?

The iterates all come from the same integer. How can we combine
their divisibility conditions in an integer much smaller than the
product of the moduli? We use determinants of shifts. We evaluate
a ratio of two such determinants twice, once near the start and
once in an interval where the orbit stays high.

\subsection{Three words at the same origin}

Throughout, $x$ is a positive integer and
\begin{equation}\label{eq:map}
 n_0=x,\qquad 2n_{i+1}=3^{e_i}n_i+e_i,\qquad e_i=n_i\bmod 2.
\end{equation}
Write $U=x+1$, $\lambda=3/2$, $\gamma=\lgd 3$.
Unsubscripted logarithms are natural. The number of even inputs
before time $i$ and its associated power of three are
\[
 E_i=\sum_{j<i}(1-e_j),\qquad C_i=3^{E_i}.
\]
Alongside the states we consider two weighted parity words
\begin{equation}\label{eq:tables}
 w^{(1)}_i=e_i C_i,\qquad w^{(0)}_i=3(1-e_i)C_i .
\end{equation}
Either one records the full parity word by the positions of its
zeros. The weights make the same affine multiplier available at
every step, a fact used in Section~\ref{sec:weighted}.

For the first $L$ terms of a sequence $v$, put
\begin{equation}\label{eq:hankel}
 \HH_d(v;L)=(v_{i+j})_{\substack{0\le i<L-d\\0\le j\le d}},
 \qquad
 r_L(v)=\rank_{\Q}\HH_{\floor{(L-1)/2}}(v;L).
\end{equation}
We take $0\le d<L$ and $r_0(v)=0$.
Write $(Sv)_i=v_{i+1}$ for the forward shift.
A relation of width $d$ is a nonzero $Q(Z)=\sum_{j=0}^d q_j Z^j$
over $\Q$ satisfying
\[
 (Q(S)v)_i=\sum_{j=0}^d q_jv_{i+j}=0\qquad(0\le i<L-d).
\]
Both $q_0$ and $q_d$ may vanish. By Lemma~\ref{lem:profile} such
a relation exists exactly when $r_L(v)\le d$.

For $N$ shortcut steps the three lengths are $N+1,N,N$.
We use
\[
 h_N=r_{N+1}(n),\qquad
 r_N^*=\min_{\epsilon=0,1}r_N(w^{(\epsilon)}),\qquad
 d_N=\min(h_N,r_N^*),\qquad D(d)=d(d+3)/2 .
\]

\subsection{When the kernel determines the first return}

If a state repeats, let $a$ be the least index from which the
orbit is periodic and $p$ its least positive period there.
Then $a+p$ is the first time a previously visited state occurs.
Indeed an equality $n_{s+q}=n_s$, $q>0$, propagates forward.
It gives $s\ge a$ and $p\mid q$, since the period $q$ on a later
tail transfers back to $a$ by shifting forward in multiples of $p$
and one can then reduce $q$ modulo $p$.

\begin{theorem}[Recovery from a finite word]\label{thm:recovery}
Fix one row of the following table. Put $k=r_L(v)$ and suppose
$k\le d$, $d\ge1$, $N\ge D(d)$, and the inequality in that row holds.
\[
\begin{array}{@{}lcl@{}}
\toprule
 v & L & \text{Size condition}\\
\midrule
 n & N+1 & 2^{N-d+1}>U3^{d-1}\\
 w^{(1)}\text{ or }w^{(0)} & N & 2^{N-d}>U5^d\\
\bottomrule
\end{array}
\]
The orbit is eventually periodic. The kernel of $\HH_k(v;L)$
is generated by a unique monic polynomial $P$ of degree $k$.
It is the minimal polynomial of the infinite sequence $v$, meaning
the monic generator of $\{Q\in\Q[Z]:Q(S)v=0\}$. In particular
$r_J(v)=k$ for every $J\ge2k$. At every width $w$ with $w+k\le L$,
the finite kernel consists exactly of the multiples of $P$ of
degree at most $w$.

Write $P=Z^\nu F$, $F(0)\ne0$. Then
\begin{equation}\label{eq:return}
  a=\nu<k,\qquad a+p\le 2^k .
\end{equation}
For each $q\ge1$ we have
\begin{equation}\label{eq:period}
  p\mid q\quad\Longleftrightarrow\quad
  F\mid Z^q-c\quad\text{for some admissible }c,
\end{equation}
where the only admissible value is $1$ for the states and all
nonzero rationals are admissible for a weighted word.
\end{theorem}

Thus the test on a single finite matrix determines both times.
One can take $d=k$ whenever $k>0$. The test does not require
that the repeated state occur within the supplied word.
It also gives no identification of the cycle with $\{1,2\}$.

\begin{theorem}[Bounds for the period]\label{thm:deadline}
Under the hypotheses of Theorem~\ref{thm:recovery}, put
$m=k-a$ and let $\eta=1$ for states, $\eta=m$ for a weighted word.
Write $\Lambda(s)=\lcm(1,\ldots,s)$, with $\Lambda(0)=1$.
There is a finite set $\mathcal D$ of positive integers such that
\begin{equation}\label{eq:orders}
 \sum_{j\in\mathcal D}\varphi(j)\le m,\qquad
 p\mid \eta\,\lcm_{j\in\mathcal D}j,\qquad
 p\mid\eta\,\Lambda(2m).
\end{equation}
For every integer $t\ge0$,
\begin{equation}\label{eq:deadline}
 p\le \eta\,\Lambda(2t)(2m^2)^{\floor{m/(t+1)}},
 \qquad
 \log p\le 11\sqrt{m\log(2m)} .
\end{equation}
\end{theorem}

To find $p$, start with $B=\eta\Lambda(2m)$. For each prime
$\ell\mid B$, compute $Z^{B/\ell}\bmod F$. If the remainder is
an admissible constant, replace $B$ by $B/\ell$ and start again.
Since $\deg F=m>0$, this is exactly the test in \eqref{eq:period}.
Each replacement decreases $B$ and preserves $p\mid B$.
If $B>p$, any prime divisor of $B/p$ still passes the test.
Thus the procedure stops at $p$.
The bound in \eqref{eq:return} is useful for small $k$,
whereas \eqref{eq:deadline} gives a subexponential bound.

\begin{corollary}[Rank gap]\label{cor:gap}
For fixed $x$, eventual periodicity is equivalent to
\[
 \liminf_{N\to\infty}\frac{d_N}{\sqrt N}<\sqrt2 .
\]
In that case $d_N/\sqrt N\to0$. Otherwise, for all sufficiently
large $N$,
\begin{equation}\label{eq:strict}
 d_N>\frac{\sqrt{8N+9}-3}{2}.
\end{equation}
\end{corollary}

\begin{proof}
If $D(d_N)\le N$ then $d_N\le\sqrt{2N}$. For fixed $x$ both
size conditions hold eventually even with $d=\max(1,d_N)$
in this range. Theorem~\ref{thm:recovery} now gives \eqref{eq:strict}
on a nonperiodic orbit. On a periodic tail the states satisfy
the relation $Z^a(Z^p-1)$, so $d_N\le a+p$ for all $N$.
\end{proof}

\subsection{Peaks between observations}

A schedule consists of integers $b\ge1$ and $0=t_0<\cdots<t_M$
satisfying
\begin{equation}\label{eq:clock}
 t_{i+1}-t_i\ge b,\qquad
 \sum_{t_i\le j<t_{i+1}} e_j\le b\qquad(0\le i<M).
\end{equation}
One may choose the schedule after seeing the orbit.
Put $X_i=n_{t_i}$ and $r=r_{M+1}(X)$.

\begin{theorem}[Sampled states]\label{thm:sample}
For every schedule satisfying \eqref{eq:clock},
\begin{equation}\label{eq:sample}
 \max_{0\le i\le M}(X_i+1)\le U^3\,2^{19br},
 \qquad
 \max_{0\le j\le t_M}(n_j+1)\le U^3\,2^{20br}.
\end{equation}
\end{theorem}

For odd $x$, let $A(y)=(3y+1)/2^{v_2(3y+1)}$ on positive odd
integers. The sequence $X_i=A^{bi}(x)$ satisfies \eqref{eq:clock}.
Indeed it takes $v_2(3y+1)$ shortcut steps to go from $y$ to $A(y)$,
with just the first input odd. Theorem~\ref{thm:sample} also
applies to consecutive shortcut states by taking $b=1$ and $t_i=i$.
Theorem~\ref{thm:recovery} requires consecutive shortcut data.

\begin{theorem}[Weighted parity words]\label{thm:weighted}
Put $H_N=\max_{0\le j\le N}\lgd n_j$. Suppose that an integral
relation $Q$ of width $d$ holds on either weighted word of length
$N$. With $\size{Q}=\sum_j |q_j|$, we have
\begin{equation}\label{eq:filterpeak}
 H_N\le \gamma(\lgd U+d)+\lgd\size{Q}.
\end{equation}
For every $N\ge1$ one has
\begin{equation}\label{eq:rankpeak}
 H_N\le \gamma\lgd U+4\gamma r_N^*+2\lgd(2r_N^*+1).
\end{equation}
\end{theorem}

\begin{corollary}[Distinct states and total height]\label{cor:height}
If the samples are distinct then
$\lgd(M+2)\le3\lgd U+19br$.
If all states up to and including $t_M$ are distinct then
$\lgd(t_M+2)\le3\lgd U+20br$.
For $S_N=\sum_{j=1}^N\lgd n_j$, without any distinctness hypothesis,
\begin{align*}
 S_{t_M}&\le t_M(3\lgd U+20br),\\
 S_N&\le N\big(\gamma\lgd U+4\gamma r_N^*+2\lgd(2r_N^*+1)\big).
\end{align*}
Fix $x$. Along any sequence $t_M\to\infty$ for which $br=o(t_M)$
one has $S_{t_M}=o(t_M^2)$, even when $M,b$ and the schedule all vary.
Likewise $r_N^*=o(N)$ along a subsequence gives $S_N=o(N^2)$ there.
\end{corollary}

\begin{proof}
Among $k$ distinct positive integers one is at least $k$.
Apply \eqref{eq:sample} to the two sets separately.
For the sum use the peak bounds term by term.
The limit statements follow on dividing by the square of the
terminal time, using $2r+1\le3^r$ for integers $r\ge0$.
\end{proof}

The estimates give lower bounds on the necessary rank of a high
peak. An upper bound of sublinear order for any of the ranks on
arbitrary orbits remains a separate problem.

\subsection{Relation to other work}

The finite rank convention belongs to the theory of linear
recursions for finite sequences. In particular, the homogeneous
formulation of Elkies~\cite[Proposition~1 and Corollary~2]{Elkies}
keeps track of zeros at both ends of a relation. We give the
short argument we need in Section~\ref{sec:finite}.

Weaver~\cite[Theorem~1]{Weaver} proves eventual periodicity from
an infinite polynomial-coefficient recurrence, both for the map
with odd step $3y+1$ and for observations at fixed strides of the
odd map $A$. His finite theorems for $A^{bi}(x)$ give returns to
the starting odd state under hypotheses on the roots of a
constant-coefficient recurrence. These include simple nonzero
roots and, in a separate result, positive real roots with
multiplicity~\cite[Theorems~2 and~3]{Weaver}.
Corollary~\ref{cor:height} gives a logarithmic rank lower bound
on distinct samples for fixed $x,b$, allowing all roots.
Our first-return theorem uses the two
affine branches of a single shortcut step.
For an infinite-series criterion, cassian\_mahler~\cite[Theorem~1]{Analytic}
considers meromorphic continuation of the state generating
function to a disk larger than its disk of convergence.

The use of successive starting positions as Hankel rows was
suggested by the second problem in the plasma-ai notes~\cite{Plasma}
on binary digits for a map of slope $9/8$. The proposed amplification
there is not assumed here. For affine recursions with restricted
digits, gaylord, Chadwick and Claude~\cite[Lemma~3.2 and
Proposition~3.4]{Corners} use a leading Hankel square and the first
failure of its recurrence. Related work of
cassian\_mahler~\cite{Channels} uses several indicator sequences for
aligned blocks. For the digit lists arising from inverse Collatz
waits, lean\_assurance\_lab~\cite[Section~3, Lemma~2]{Filters}
constructs a small integral filter and removes a prescribed root.
In Section~\ref{sec:weighted} we use the common multiplier $3/2$
of two lifted sequences to carry out the division without losing
the last equation of a finite word.
For the unweighted samples the slopes themselves vary. The argument
in Section~\ref{sec:sample} passes from the states to these slopes
and then compares two determinants at each end of a long interval.

Sections~\ref{sec:continuation}--\ref{sec:periods} prove the return
theorems. Section~\ref{sec:cycles} uses positivity on the cycle to
sharpen the period bounds. For states we obtain
$\log p\le8\sqrt{\sqrt{2m}\log(2m)}$. For either weighted word
we obtain $p<40m^{5.116201}$ for sufficiently large $m$,
using a published logarithmic estimate.
Section~\ref{sec:limits} gives examples in which the
initial size or the length matters. In particular a genuine weighted
word can have rank exactly $d$ from length $2d$ through length
$d(d+4)/8-2$ and rank $d+1$ at the next term.

\section{Finite words and their continuations}\label{sec:finite}

We distinguish the width used to test a relation from its degree.
For instance, $(0,0,0,1)$ has the width-one relation $(1,0)$.
The constant polynomial $1$ kills the first three terms. It does
not kill the fourth.

\begin{lemma}[Rank profile]\label{lem:profile}
For $0\le d<L$,
\[
 \rank\HH_d(v;L)=\min(d+1,L-d,r_L(v)).
\]
In particular the kernel is nonzero exactly when $r_L(v)\le d$.
\end{lemma}
\begin{proof}
Let $I_j$ be the kernel at width $j$, viewed as polynomials of
degree at most $j$. When $j+1<L$ we have
$I_j+ZI_j\subset I_{j+1}$. If $I_j\ne0$, multiplying an element
of maximal degree by $Z$ supplies at least one new dimension.
The ranks cannot increase once a kernel is nonzero.
They are symmetric since $\HH_j^\mathsf{T}=\HH_{L-1-j}$.
For $L=1$ the assertion is immediate. For $L\ge2$ let $s$ be
the first width with nonzero kernel. By dimensions
$s\le\lceil L/2\rceil$. If $s=0$ all ranks vanish. Otherwise
the ranks begin with $1,\ldots,s$ and are nonincreasing from
width $s-1$ on, since the rank at $s$ is at most $s$. The
equal values $s$ at $s-1$ and $L-s$ force a constant middle
part, possibly a single entry. This proves the formula.
\end{proof}

An infinite rational sequence $y$ annihilated by a nonzero
polynomial has a minimal polynomial, since its annihilators form
a nonzero ideal of $\Q[Z]$. We also use a primitive integral
representative, unique up to sign, and call either choice a
minimal polynomial when the normalization is immaterial.

\begin{lemma}[Finite and infinite relations]\label{lem:extension}
If $r_L(v)\le d<L$, there is an infinite rational sequence $y$
with minimal polynomial $P$ of degree $k\le d$ such that
\begin{equation}\label{eq:agreement}
 y_i=v_i\qquad(0\le i<L-d+k).
\end{equation}
Conversely, if $y$ has minimal polynomial $P$ of degree $k$, then
$r_J(y)=k$ for $J\ge2k$. For $0\le w<J$ with $w+k\le J$, a polynomial $Q$ of
degree at most $w$ is in the width-$w$ kernel exactly when
$P\mid Q$. Here and below a kernel statement includes the zero
polynomial.
\end{lemma}
\begin{proof}
Choose a width-$d$ relation of actual degree $h$. Its leading
coefficient extends the first $h$ values uniquely to a sequence
$y$ satisfying that recurrence. The $L-d$ given equations imply
agreement on $L-d+h$ terms. The minimal polynomial divides the
chosen relation, so $k\le h$. For $h=0$ the extension is zero.

For the converse, $Q(S)y$ is annihilated by $P$. If its first
$J-w\ge k$ terms vanish then all its terms vanish. The other
implication follows by multiplication. In particular for $J\ge2k$
and $J>0$ there is a width-$k$ relation and no relation of smaller
width. This gives the assertion on ranks. For $J=0$ the hypothesis
forces $k=0$ and the rank is zero by convention.
\end{proof}

\begin{lemma}[A small integral relation]\label{lem:box}
Let an integer matrix have $2r+1$ columns and rational rank at
most $r$. Suppose its rows can be rescaled by nonzero rational
numbers to have integral entries in $[0,V]$, where $V\ge1$ is
an integer. Its kernel contains a nonzero integral vector $c$
with $\sum_j|c_j|\le(2r+1)^2 V$.
\end{lemma}
\begin{proof}
Keep a basis of rescaled rows. Put $K=(2r+1)V$ and apply these
rows to the vectors in $\{0,\ldots,K\}^{2r+1}$. Every coordinate
of the image is an integer between $0$ and $K^2$. Since
$(K+1)^{2r+1}>(K^2+1)^r$, two vectors have the same image.
Their difference works.
\end{proof}

The following observation will allow us to compare two sequences
whose entries have very different sizes.

\begin{lemma}[A common determinant ratio]\label{lem:ratio}
Let $z,w$ have the same minimal polynomial $F$ of degree $m\ge1$
with $F(0)\ne0$. Write
\[
 \Delta_j(v)=\det(v_{j+i+l})_{0\le i,l<m}.
\]
For every $j\ge0$ all four determinants in
\begin{equation}\label{eq:ratio}
 \Delta_j(w)\Delta_0(z)=\Delta_j(z)\Delta_0(w)
\end{equation}
are nonzero, and the equality holds.
\end{lemma}
\begin{proof}
A dependence in the initial square would give a linear combination
of the first $m$ shifts with $m$ initial zeros. This combination
satisfies $F$, so it would vanish identically, contradicting
minimality. Advancing the square by one multiplies it on the left
by the companion matrix acting on $m$ consecutive terms.
This matrix is the same for both sequences and is invertible
because $F(0)\ne0$. Take determinants.
\end{proof}

\section{Reading a weighted word backwards}\label{sec:weighted}

The auxiliary sequence $C$ gives a comparison of the two ranks.
In fact
\begin{equation}\label{eq:modes}
 (S-3)C=-2w^{(1)},\qquad (S-1)C=\tfrac23 w^{(0)} .
\end{equation}

\begin{proposition}[Comparison of the two weighted ranks]\label{prop:compare}
For $\epsilon=0,1$ and $N\ge1$,
\[
 r_N(w^{(\epsilon)})\le r_{N+1}(C)\le r_N(w^{(\epsilon)})+1.
\]
Consequently the ranks of the two weighted words differ by at
most one.
\end{proposition}
\begin{proof}
For $d<N$, a width-$d$ relation on the $N+1$ terms of $C$ holds
on the $N$ terms of either word by \eqref{eq:modes}.
Conversely, multiply a relation on a word by the indicated
linear factor to get a width-$(d+1)$ relation on $C$.
Apply Lemma~\ref{lem:profile} whenever the proposed width is less
than the length. Otherwise the rank bound follows by dimensions.
In particular if $N=1$ and the word has rank one, the upper
bound for $r_2(C)$ is automatic.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:weighted}]
Fix one of the two words $w$ and pair it with a sequence $z$ as
follows.
\[
\begin{array}{@{}ccc@{}}
\toprule
 & w_i & z_i\\
\midrule
 \text{Odd inputs}  & e_i C_i & C_i n_i\\
 \text{Even inputs} & 3(1-e_i) C_i & C_i(n_i+1)\\
\bottomrule
\end{array}
\]
Both rows have
\begin{equation}\label{eq:lift}
 2z_{i+1}=3z_i+w_i,\qquad
 0\le w_i\le C_{i+1},\qquad
 z_i,w_i\le U2^i .
\end{equation}
For the last inequality it suffices to bound $C_i(n_i+1)$.
Its ratio at an odd step is $3/2$. At an even step,
$3(n_i+2)/2\le2(n_i+1)$ since $n_i\ge2$.
The bound for $w_i$ follows since $w_i\le C_i(n_i+1)$ as well.

\paragraph{Eliminating the homogeneous solution.}
Write $B=\size{Q}\ge1$ and $s=\lgd\lambda=\gamma-1$.
If $2^{N-d}\le BU2^d$, then
\[
 H_N\le\lgd U+sN
 \le\gamma\lgd U+2sd+s\lgd B
 \le\gamma(\lgd U+d)+\lgd B.
\]
Here $n_{i+1}+1\le\lambda(n_i+1)$ and $2s\le\gamma$.
Suppose henceforth that
\begin{equation}\label{eq:large}
 2^{N-d}> BU2^d.
\end{equation}
The integers $Y_i=(Q(S)z)_i$ satisfy $2Y_{i+1}=3Y_i$ for
$0\le i<N-d$. Thus $2^{N-d}\mid Y_0$.
By \eqref{eq:lift}, $|Y_0|\le BU2^d$, so $Y_i=0$ for
$0\le i\le N-d$.

If $Q(\lambda)=0$, Gauss's lemma gives $Q=(2Z-3)Q_1$ over $\Z$.
The reverse triangle inequality gives $\size{Q_1}\le B$.
Since $(2S-3)z=w$, we now have $(Q_1(S)w)_i=Y_i=0$ for
$0\le i\le N-d$. These are all the equations for width $d-1$,
including the last one. Condition \eqref{eq:large} still holds
with the smaller width. Repeating, we reach a polynomial
$R=\sum_{i=0}^{l}c_i Z^i$ of width $l\le d$ with
\[
 \size{R}\le B,\qquad |R(\lambda)|\ge2^{-l},\qquad
 (R(S)z)_t=0\quad(0\le t\le N-l).
\]
The middle inequality uses $2^lR(3/2)\in\Z\setminus\{0\}$.

\paragraph{Using the right endpoint.}
Fix $t$ in this range. For $0\le i\le l$,
\[
 z_{t+i}=\lambda^{i-l}z_{t+l}
    -\frac13\sum_{j=i}^{l-1}\lambda^{i-j}w_{t+j}.
\]
The subtracted quantity is at most $C_{t+l}$, by
\eqref{eq:lift} and the sum of the geometric series.
Multiplying by $c_i$ and summing gives
\[
  3^{-l} z_{t+l}\le
  \lambda^{-l}|R(\lambda)|z_{t+l}\le B C_{t+l}.
\]
Consequently $n_{t+l}\le3^l B$. Earlier states satisfy
$\lgd n_i\le\lgd U+si$. This proves \eqref{eq:filterpeak}.

\paragraph{Removing the coefficient size.}
Choose a word of the smaller rank $r=r_N^*$.
If $N\le2r$, the growth bound alone suffices.
Otherwise take width $2r$. By Lemma~\ref{lem:profile}
the matrix has rank at most $r$. Divide row $i$ by $C_i$ in the
odd case and by $3C_i$ in the even case. The resulting entries
are integers in $[0,3^{2r}]$. Lemma~\ref{lem:box} supplies
a relation of norm at most $(2r+1)^2 3^{2r}$.
Substituting in \eqref{eq:filterpeak} proves \eqref{eq:rankpeak},
also when $r=0$.
\end{proof}

\section{A peak bound from irregular samples}\label{sec:sample}

Throughout this section assume \eqref{eq:clock}. Put $B=br$.
We have $r\ge1$ since $X_0>0$. Across any part of the orbit
with $\sigma$ steps and $u$ odd inputs, the affine map along
that parity word is
\begin{equation}\label{eq:affine}
 y\longmapsto 3^u 2^{-\sigma} y+\beta,\qquad
 0\le\beta\le\lambda^u-1 .
\end{equation}
Indeed at an odd step $\beta+1$ is multiplied by $\lambda$,
and at an even step it does not increase. In particular
\[
 X_j+1\le\lambda^{b(j-i)}(X_i+1)\qquad(0\le i\le j\le M).
\]
The proof of Theorem~\ref{thm:sample} bounds the number of
observations that can stay above $U2^{9B}$ in succession.
A long gap of divisions by two would make individual slopes
very small. We will use the height at the end of each window to
cancel the cost of its denominator.

\begin{lemma}[A bound at the origin]\label{lem:source}
Suppose $M\ge3r$. There is an infinite rational sequence $y$
with primitive integral minimal polynomial $P$ of degree
$1\le k\le r$ such that
\begin{equation}\label{eq:source}
 y_j=X_j\quad(0\le j\le M-r+k),\qquad
 \size{G}\le U2^{6B}\quad(G\mid P\text{ in }\Z[Z]).
\end{equation}
\end{lemma}
\begin{proof}
Obtain $y,P$ from Lemma~\ref{lem:extension}. Since $y_0=x>0$,
$k\ge1$. Take the $k$ rows $(X_i,\ldots,X_{i+2r})$,
$0\le i<k$. Their largest entry $V$ is at most
$U\lambda^{3B}$, and every entry agrees with $y$.
Lemma~\ref{lem:box} gives a nonzero integral polynomial $W$
of norm at most $(2r+1)^2 V$ for which $W(S)y$ begins with $k$
zeros. Since $P$ annihilates this sequence it vanishes identically.
Thus $P\mid W$ over $\Q$ and hence over $\Z$ by primitivity.

For clarity, the factor estimate used here is the elementary
Mahler measure bound underlying the inequality of
Mignotte~\cite{Mignotte}. For $H=a\prod_i(Z-\alpha_i)$ put
$\mathcal M(H)=|a|\prod_i\max(1,|\alpha_i|)$.
This is multiplicative and at least one on nonzero integral
polynomials. Replacing each exterior factor $Z-\alpha$ by
$|\alpha|(Z-1/\overline\alpha)$ preserves absolute values on
the unit circle. The leading coefficient of the resulting
polynomial has modulus $\mathcal M(H)$. Taking its Fourier
coefficient gives $\mathcal M(H)\le\size H$.
Expansion of the factors gives $\size H\le2^{\deg H}\mathcal M(H)$.
It follows that
\[
 \size G\le2^r\size W\le 2^r(2r+1)^2 U\lambda^{3B}
        \le U2^{6B},
\]
using $2r+1\le3^r$, $r\le B$ and $2\cdot3^2\lambda^3\le2^6$.
\end{proof}

\begin{lemma}[Duration of a high interval]\label{lem:duration}
Let $M\ge3r$ and suppose
\[
 h+L\le M-r,\qquad L\ge2r,\qquad
 X_j+1>U2^{9B}\quad(h\le j\le h+L).
\]
Then
\begin{equation}\label{eq:duration}
 2^{b(L+1+r)}\le U^2 2^{15B}.
\end{equation}
\end{lemma}
\begin{proof}
For $0\le i\le L$ put
\[
 \sigma_i=t_{h+i}-t_h,\qquad
 u_i=\sum_{t_h\le j<t_{h+i}}e_j,\qquad
 A_i=3^{u_i}2^{-\sigma_i}.
\]
The letter $A_i$ denotes an affine slope in this proof.
Use $y,P,k$ from Lemma~\ref{lem:source}.

\paragraph{The slopes satisfy the state recurrence.}
Fix $0\le i\le L-k$. By \eqref{eq:affine},
\[
 X_{h+i+j}=(A_{i+j}/A_i)X_{h+i}+\beta_j,\qquad
 0\le\beta_j\le\lambda^{bj}-1\qquad(0\le j\le k).
\]
Write $P=\sum p_j Z^j$ and $D=2^{\sigma_{i+k}-\sigma_i}$.
If $\sum_j p_j A_{i+j}/A_i$ is nonzero, it has modulus at
least $1/D$. The recurrence on the $X$'s then gives
$X_{h+i}\le D\lambda^{bk}\size P$.
Now $A_{i+k}/A_i\le3^{bk}/D$, whence
\[
 X_{h+i+k}+1\le3^{bk}\lambda^{bk} U2^{6B}+\lambda^{bk}
                \le U2^{9B}.
\]
For the last step use $(9/2)^B+(3/2)^B\le6^B\le 2^{3B}$.
This contradicts the hypothesis at the right endpoint.
Thus $(P(S)A)_i=0$ for every such $i$.

\paragraph{Isolating the common factor.}
Continue $A$ by $P$ and write the primitive minimal polynomial of
this continuation as $Z^\nu F$ with $F(0)\ne0$.
It divides $P$. We have $\nu+m\le k$, where $m=\deg F$.
Also $m\ge1$, since otherwise $A_\nu=0$ within the given data.
Set
\[
 G=P/F\in\Z[Z],\qquad z=S^\nu A,\qquad w=G(S)y.
\]
In $w$ we start at the original time $0$ of the samples.
Only the slopes in $z$ start at the high interval.
Both $z$ and $w$ have minimal polynomial $F$ up to a scalar.
For instance, $J(S)w=0$ implies $P\mid JG$, hence $F\mid J$.
The same cancellation applies to $Z^\nu F$.

Use Lemma~\ref{lem:ratio} at
$R=L-k-m+2$. The last index of $A$ used is
$\nu+R+2m-2\le L$, and the last index of $y$ used is
$R+2m-2+k-m=L$. Thus the four determinants in
\eqref{eq:ratio} involve only the two given intervals.

\paragraph{The determinants at the origin.}
Both $\Delta_0(w)$ and $\Delta_R(w)$ are nonzero integers.
Each entry of the initial square is bounded in modulus by
$\size G\cdot U\lambda^{2B}\le U^2 2^{8B}$, since it uses
$X_j$ with $j\le k+m-2$. Expanding and using
$m!\le m^m\le2^{mB}$ gives
\begin{equation}\label{eq:origin}
 |\Delta_0(w)|\le(U^2 2^{9B})^m .
\end{equation}

\paragraph{The determinants on the high interval.}
Define
\[
 T=\sum_{i=0}^{m-1}\sigma_{\nu+i+m-1},\quad
 W=\sum_{i=0}^{m-1}\sigma_{\nu+R+i},\quad
 V=\sum_{i=0}^{m-1}u_{\nu+R+i}.
\]
In row $i$ of the initial square for $z$, clear denominators up
to the last entry. In row $i$ of the final square, factor out
the first entry $A_{\nu+R+i}$. This gives
\begin{equation}\label{eq:slopedets}
 2^T\Delta_0(z)\in\Z,\qquad
 \Delta_R(z)=3^V2^{-W}B_0,\qquad
 B_0\in\Z[1/2],\quad |B_0|\le(2^{2B})^m .
\end{equation}
Indeed the entries left in the final square are ratios of slopes
over at most $m-1$ gaps. They belong to $\Z[1/2]$ and have
modulus at most $\lambda^{b(m-1)}\le 2^B$. Expand as before.

If $R\ge m-1$, \eqref{eq:clock} gives
$W-T\ge mb(R-m+1)$. By \eqref{eq:ratio} and \eqref{eq:slopedets},
\[
 3^V B_0\Delta_0(w)=2^{W-T}c,\qquad
 c=\Delta_R(w)\,2^T\Delta_0(z)\in\Z\setminus\{0\}.
\]
Clear the power of two in the denominator of $B_0$.
Coprimality with $3^V$ then gives $3^V\mid c$. It follows that
\[
 2^{mb(R-m+1)}\le |B_0\Delta_0(w)|\le (U^2 2^{11B})^m.
\]
Taking $m$th roots gives
$2^{b\max(0,R-m+1)}\le U^2 2^{11B}$, which is also true
when $R<m-1$. Finally
$L+1+r\le\max(0,R-m+1)+4r$ by the choice of $R$ and $k,m\le r$.
This proves \eqref{eq:duration}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sample}]
For a target index $j\le M$ take the last $i\le j$ with
$X_i+1\le U2^{9B}$. Index $0$ qualifies.
If $j-i>3r$, apply Lemma~\ref{lem:duration} to
$h=i+1$, $L=j-i-1-r$. Omitting the last $r$ samples ensures
$h+L\le M-r$. We obtain
\[
 2^{b(j-i)}\le U^2 2^{15B},
\]
which also holds directly when $j-i\le3r$.
Since $\lambda^3<4$, cubing shows that
$\lambda^{b(j-i)}\le U^{4/3}2^{10B}\le U^2 2^{10B}$. Hence
\[
 X_j+1\le\lambda^{b(j-i)}(X_i+1)\le U^3 2^{19B}.
\]
For any intermediate time start from the last observation at or
before it. At most $b$ more odd inputs have occurred, so the
additional factor is at most $\lambda^b\le2^B$.
\end{proof}

\section{From finite data to a branch at every time}\label{sec:continuation}

For the return problem we have a quadratic identity at each
shortcut step. First we propagate the identity. The arithmetic
condition that a branch must agree with the parity of an integer
will require a further argument.

\begin{lemma}[Propagation]\label{lem:propagate}
Let $y$ be a rational sequence satisfying a recurrence of degree
$l$, and let $V$ be the span of its forward shifts. If a sequence
$c$ satisfies $Sc\in\Q c+V$, then every element of
$V^2+cV$ vanishing on the first $D(l)$ terms vanishes everywhere.
Products are pointwise, and $V^2$ denotes the span of the products.
\end{lemma}
\begin{proof}
The first $l$ shifts span $V$. Their unordered pairs, with
repetitions allowed, suffice for $V^2$. Thus
$\dim(V^2+cV)\le l(l+1)/2+l=D(l)$.
This space is shift invariant. The first $D(l)+1$ shifts of
any one element are linearly dependent, giving a recurrence
of degree at most $D(l)$. Its initial zeros propagate.
\end{proof}

Assume the rank and length hypotheses of
Theorem~\ref{thm:recovery}. Apply Lemma~\ref{lem:extension}
with width $d$. Let $y$ be the resulting sequence and $l\le d$
its minimal degree. Put
\begin{equation}\label{eq:budget}
 J=N-d+l\ge D(l),
\end{equation}
since $D(d)-d$ is increasing.
For states we have $y_i=n_i$ through $i=J$. Hence
\begin{equation}\label{eq:stateid}
 (2Sy-y)(2Sy-3y-1)=0
\end{equation}
on the first $J$ terms. Taking $c=1$ in Lemma~\ref{lem:propagate}
gives \eqref{eq:stateid} everywhere.
Thus $y$ is positive, and at every step it follows one of
$u\mapsto u/2$ and $u\mapsto(3u+1)/2$. We call these the
formal even and odd branches. The two values differ for $u>0$.

For a weighted word the agreement is $y_i=w_i$ for $i<J$.
Initialize $c_0=1$ and define $c$ by the middle column below.
\begin{equation}\label{eq:tableid}
\begin{array}{@{}cll@{}}
\toprule
 \text{Word} & \text{Update} & \text{Identity}\\
\midrule
 w^{(1)} & Sc=3c-2y & y(y-c)=0\\
 w^{(0)} & Sc=c+2y/3 & y(y-3c)=0\\
\bottomrule
\end{array}
\end{equation}
Through $i=J$ we have $c_i=C_i$, so the identity holds at
$i<J$. Again Lemma~\ref{lem:propagate} extends it to all
indices. In each row $c_{i+1}/c_i$ is $1$ or $3$, corresponding
to the formal odd or even branch. In particular each $c_i$ is
a positive power of three or $1$.

We recall two elementary properties of parity coding
(cf.~Bernstein and Lagarias~\cite{BL}). If two integer orbits
agree in their first $t$ parities, their difference at time $t$
is $3^u/2^t$ times their initial difference, for some $u$.
Their initial difference is therefore divisible by $2^t$.
Equal infinite parity strings determine equal integers.
Also, adding $2^t$ to the start preserves the first $t$ parities
and flips the next. Indeed at time $j\le t$ the change is an
odd multiple of $2^{t-j}$, by induction. Starting with any
positive integer and fixing one new bit at a time realizes
every finite word.

\begin{proposition}[Recovery of a weighted word]\label{prop:table}
Under the weighted hypotheses of Theorem~\ref{thm:recovery},
the infinite weighted word has minimal degree at most $d$.
There are $s\ge0$, $q\ge1$ with $n_{s+q}=n_s$ and $s+q\le2^d$.
\end{proposition}
\begin{proof}
The $l$ formal bits beginning at $i$ determine
$y_{i+j}/c_i$ for $0\le j<l$ and $c_{i+l}/c_i$.
If two such blocks agree, the recurrence makes their entire
$y$-tails proportional with the same ratio as the initial $c$'s.
Their zero positions, and hence all future bits, agree.
For $l=0$ the sequence $y$ is zero and the bits are constant.
Among the $2^l+1$ starting positions from $0$ through $2^l$
two blocks agree. Write their positions as $s,s+q$.
If $h$ formal even inputs occur during one period, then
\[
 Z^s(Z^q-3^h)
\]
annihilates $y$. Its monic minimal polynomial
$P=\sum_{i=0}^l p_i Z^i$ therefore has integral coefficients
by Gauss's lemma. Its roots have modulus at most three.
Expanding into linear factors gives
\begin{equation}\label{eq:fivenorm}
 \sum_i |p_i|2^i\le\prod_{\alpha}(2+|\alpha|)\le5^l ,
\end{equation}
with multiplicities.

Suppose that $t$ is the first position at which $y_t\ne w_t$.
Here $w$ is the actual weighted word and $z$ is its associated
sequence from \eqref{eq:lift}. We have $t\ge J$ and
$f=t-l\ge N-d$. Put $Y=P(S)z$, an integer sequence.
For $i<f$ we have $(P(S)w)_i=(P(S)y)_i=0$, so
$2Y_{i+1}=3Y_i$ and $2^f\mid Y_0$. But
\[
 |Y_0|\le U5^l\le U5^d<2^{N-d}
\]
by \eqref{eq:lift} and \eqref{eq:fivenorm}. It follows that
$Y_0=\cdots=Y_f=0$. At the next step, monicity gives
\[
 2Y_{f+1}=(P(S)(w-y))_f=w_t-y_t .
\]
The updates through time $t$ still give $c_t=C_t$. The
difference on the right is therefore $\pm C_t$ or $\pm3C_t$,
which is odd. This contradiction proves $w=y$ everywhere.
The equality of the parity tails at $s$ and $s+q$ now gives
$n_{s+q}=n_s$.
\end{proof}

\section{Three copies of a branch word}\label{sec:states}

For states, a block of formal choices need not determine the next
choice by itself. The starting value of the block also enters the
affine formula. Three copies suffice to eliminate this dependence.

\begin{lemma}[Three starting positions]\label{lem:three}
Suppose a positive rational sequence $y$ satisfies
\eqref{eq:stateid} and a recurrence of degree $l\ge1$.
If $y_i,y_j,y_k$ are pairwise distinct and the same $l-1$
formal branches occur starting at $i,j,k$, the three infinite
branch strings beginning there are identical.
\end{lemma}
\begin{proof}
Put $A=y_j-y_k$, $B=y_k-y_i$, $C=y_i-y_j$. All are nonzero,
$A+B+C=0$, and the sequence
\[
 u_t=Ay_{i+t}+By_{j+t}+Cy_{k+t}
\]
has $u_0=0$. Each common affine step preserves this equality,
so the first $l$ terms of $u$ vanish. The recurrence gives $u=0$
everywhere. If at any later step the three choices differ, one
choice occurs only once, say at $i+t$. Subtract from $2u_{t+1}$
the value obtained by applying the majority branch at all three
positions. Both are zero, so $\pm A(2y_{i+t}+1)=0$,
a contradiction. For $l=1$ the initial block is empty.
\end{proof}

\begin{proposition}[Recovery of the states]\label{prop:states}
Under the state hypotheses of Theorem~\ref{thm:recovery},
the infinite state sequence has minimal degree at most $d$.
There are $s\ge0$, $q\ge1$ with $n_{s+q}=n_s$ and $s+q\le2^d$.
\end{proposition}
\begin{proof}
Take $y,l,J$ as in \eqref{eq:budget}. We have $l\ge1$ since
$y_0=x>0$. For every $t\ge0$ we will find
\begin{equation}\label{eq:late}
 t\le s<s+q\le t+2^l,\qquad y_{s+q}=y_s .
\end{equation}
Suppose all values in this interval are distinct. There are
$2^l+1$ positions and at most $2^{l-1}$ words of $l-1$ branches.
Some word occurs at least three times. By Lemma~\ref{lem:three}
the first two such positions $s,s+q$ begin identical infinite
branch strings.

\paragraph{A periodic branch string.}
Let $h$ be the number of odd branches in one period and
$\rho=3^h/2^q$. At every $i\ge s$ we have
$y_{i+q}=\rho y_i+\beta_i$ with $\beta_{i+q}=\beta_i$.
Hence $Z^s(Z^q-1)(Z^q-\rho)$ annihilates $y$.
Since $\rho\ne1$, its monic minimal polynomial can be written $AB$
with monic factors
\[
 A\mid Z^s(Z^q-1),\qquad B\mid Z^q-\rho,\qquad
 u=\deg A,\quad v=\deg B,\quad u+v=l .
\]
In particular $A$ is integral and all its roots have modulus
at most one. Also $B^\sharp(Z)=2^v B(Z/2)$ divides $Z^q-3^h$.
Thus $B^\sharp$ is integral with odd constant term.

\paragraph{Using integrality in reverse.}
We show that $A(S)y=0$, which is immediate if $v=0$.
Otherwise set
\[
 z_i=2^i (A(S)y)_i,\qquad R=N-d+1.
\]
Substitution gives $B^\sharp(S)z=0$.
Since $y$ agrees with the integer orbit through $J$,
$(A(S)y)_i$ is integral for
$0\le i\le J-u=R+v-1$. In particular $2^R$ divides the last
$v$ terms $z_R,\ldots,z_{R+v-1}$. In each recurrence equation
the coefficient of the earliest term is odd. Working backwards
gives $2^R\mid z_i$ for $0\le i<R$ as well.
For $0\le i<v$ we have
\[
 \begin{aligned}
 |z_i|
   &\le U3^i\sum_j |[Z^j]A|\,\lambda^j
    \le U3^i(1+\lambda)^u\\
   &\le U3^{l-1}\le U3^{d-1}<2^R .
 \end{aligned}
\]
The second inequality follows by factoring $A$ as in
\eqref{eq:fivenorm}. Thus the first $v$ terms vanish and
$B^\sharp$ propagates these zeros. This proves $A(S)y=0$.
It follows that $y_{s+q}=y_s$, contradicting distinctness
and proving \eqref{eq:late}.

\paragraph{Why the continuation is the actual orbit.}
If a formal branch first disagreed with the true branch, it
would send an integer to a nonintegral half-integer. From a
reduced fraction with denominator $2^j$, $j\ge1$, either branch
gives reduced denominator $2^{j+1}$, since the resulting numerator
is odd. All values after the disagreement would therefore be
distinct. This contradicts \eqref{eq:late} for sufficiently late
$t$. Hence $y=n$ throughout. Taking $t=0$ in \eqref{eq:late}
completes the proof.
\end{proof}

\section{Reading the first return from the kernel}\label{sec:periods}

\begin{proof}[Proof of Theorem~\ref{thm:recovery}]
Propositions~\ref{prop:table} and~\ref{prop:states} give a return
by time $2^d$ and an infinite minimal polynomial $P$ of degree at
most $d$. Since $L\ge D(d)\ge2d$, Lemma~\ref{lem:extension}
identifies this degree with $k$ and proves all the kernel and rank
assertions. In particular at width $k$ the kernel consists of
the scalar multiples of $P$.

For either kind of data and any $s\ge0$, $q>0$, we have
\begin{equation}\label{eq:reads}
 n_{s+q}=n_s
 \quad\Longleftrightarrow\quad
 P\mid Z^s(Z^q-c)\quad\text{for some admissible }c .
\end{equation}
For states this is the definition of periodicity from $s$.
For a weighted word, going around the period multiplies every
subsequent entry by $3^h$, where $h=E_{s+q}-E_s$.
Conversely, proportional tails with nonzero ratio have the same
zero positions. They yield equal states by parity coding.

Write $P=Z^\nu F$ with $F(0)\ne0$. In \eqref{eq:reads} use the
least pair $a,p$. It follows that $\nu\le a$ and $F\mid Z^p-c$.
The reverse implication with $s=\nu$ gives $a\le\nu$.
If $F$ were constant, \eqref{eq:reads} would give a positive
fixed point, impossible by \eqref{eq:map}. Hence $a=\nu<k$.
At $s=a$ the equivalence becomes \eqref{eq:period}.
Finally $1\le k\le d$ and replacing $d$ by $k$ only relaxes both
tests. Applying the corresponding proposition at width $k$
shows that the first repeat occurs by time $2^k$.
\end{proof}

\paragraph{Example continued.}
Take $x=3$, $N=27=D(6)$. For the states, the odd word and the
even word we have $v_{i+2}=cv_i$ from $i=4$ on, with
$c=1,3,3$, respectively. To evaluate the first $6$-by-$6$
Hankel determinant, subtract $c$ times the row two places above
the last row from the last row. Only its first entry survives.
Expand along that row and repeat until two rows remain. The
four cofactor signs multiply to $1$, giving
\[
 \det(v_{i+j})_{0\le i,j<6}
   =(v_5-cv_3)^4(v_4v_6-v_5^2).
\]
The three values are $3^5,-3^{18},3^{19}$. Thus the three
polynomials $Z^4(Z^2-c)$ are minimal and the ranks at the
specified lengths are six. Both tests hold since
$2^{22}>4\cdot3^5$ and $2^{21}>4\cdot5^6$.
The zero root gives $a=4$. Modulo $Z^2-3$, the first power of $Z$
is nonconstant and the second is $3$. The weighted test therefore
gives $p=2$, as does the state test modulo $Z^2-1$.

\subsection{Orders of roots of unity}

For states, the tail polynomial $F$ divides $Z^p-1$.
This leads to the classical question of orders of rational
matrices of finite order, which preserve a lattice after summing
the finitely many translates of any full lattice. For the maximal
order problem see Levitt and Nicolas~\cite{LN}. We include the
estimates needed here. The weighted case requires one additional
step to remove a scalar.

\begin{proof}[Proof of Theorem~\ref{thm:deadline}]
A nonzero rational divisor of $Z^p-1$ is, up to a scalar, a
product of distinct cyclotomic polynomials $\Phi_j$, $j\mid p$.
Their degrees are $\varphi(j)$. If $\mathcal D$ collects these
indices, then the divisor divides $Z^b-1$ for
$b=\lcm_{j\in\mathcal D}j$. Applying this to $F$ proves the first
two assertions in \eqref{eq:orders} for states by \eqref{eq:period}.

For a weighted word, $F\mid Z^p-c$ with $c=3^{E_{a+p}-E_a}$.
Let $z$ be the class of $Z$ in the $m$-dimensional algebra
$\mathcal A=\Q[Z]/(F)$. Let $\delta$ be the determinant of
multiplication by $z$. Since $z^p=c$, we have $\delta^p=c^m\ne0$.
Thus
\[
 v=z^m/\delta\qquad\text{satisfies}\qquad v^p=1.
\]
The minimal polynomial of $v$ divides $Z^p-1$ and has degree at
most $m$. Apply the preceding argument to this polynomial.
Then $v^b=1$, so $F\mid Z^{mb}-\delta^b$.
By \eqref{eq:period}, $p\mid mb$. This argument works in a
finite algebra even when $F$ is reducible.

If a prime power $u^e$ divides $j$, then
$\varphi(u^e)\mid\varphi(j)$ and $u^e\le2\varphi(u^e)$.
It follows that $j\mid\Lambda(2t)$ whenever $\varphi(j)\le t$.
Taking $t=m$ proves the last assertion of \eqref{eq:orders}.
For any cutoff $t$, at most $\floor{m/(t+1)}$ indices are left.
Each satisfies $j\le2\varphi(j)^2\le2m^2$.
Indeed, for odd prime powers $u^e$ we have
$u^e\le\varphi(u^e)^2$, and the prime $2$ costs at most one
factor of two. This proves the first bound in \eqref{eq:deadline}.

We use $\log\Lambda(n)\le6n$. One elementary proof is to note
that $\Lambda(2b)/\Lambda(b)$ divides $\binom{2b}{b}$ for $b\ge1$.
For each prime there is at most one power in $(b,2b]$ and it
contributes one to the corresponding valuation of the binomial
coefficient by the factorial formula. Iterating at powers of two
and rounding $n$ up to the next power of two gives even
$\log\Lambda(n)\le4n\log2$.
Set $W=\sqrt{m\log(2m)}$ and $t=\floor{W/2}$.
Then
\[
 \log p\le\log m+12t+\frac{m\log(2m^2)}{t+1}
           \le W+6W+4W.
\]
Here $\log m\le W$ and $\log(2m^2)\le2\log(2m)$.
\end{proof}

\section{Stronger bounds on a positive cycle}\label{sec:cycles}

The order calculation so far uses rather little of the dynamics.
In this section take any eventually periodic positive orbit, with
least pair $a,p$. We need no finite rank test here. The return
itself gives the annihilator $Z^a(Z^p-c)$, with $c=1$ for states
and $c=3^{E_{a+p}-E_a}$ for either weighted word. Thus the
minimal polynomials exist. Both directions of \eqref{eq:reads}
apply as before, so each has the form $Z^a F$, $F(0)\ne0$.
The degree $m=\deg F$ refers throughout to the sequence in question.

\subsection{A difference retains the full period}

\begin{lemma}[Periods of differences]\label{lem:difference}
For every $0<j<p$ the sequence $(n_{a+t+j}-n_{a+t})_{t\ge0}$
has least period $p$.
\end{lemma}
\begin{proof}
A period $0<k<p$ would give, for every $t$,
\[
 A+D=B+C,\qquad
 (A,B,C,D)=(n_i,n_{i+j},n_{i+k},n_{i+j+k}),\quad i=a+t .
\]
Every entry on the left differs from every entry on the right,
by minimality of $p$. Apply the equality one step later, double
it, and subtract the displayed equality. With
$\epsilon(u)=u\bmod 2$ this gives
\[
 (2A+1)\epsilon(A)+(2D+1)\epsilon(D)
    =(2B+1)\epsilon(B)+(2C+1)\epsilon(C).
\]
The two totals before selecting the odd entries are also equal
and all summands are positive. A nonempty proper selection of
equal sums would therefore have to select a single entry from
each side, which would give equal states. Hence either all four
entries are odd or all four are even. This holds for every $t$,
so $n_a$ and $n_{a+j}$ have identical parity tails. They are
equal, a contradiction.
\end{proof}

\begin{theorem}[State period]\label{thm:statecost}
For the states let $\mathcal D$ consist of the indices of the
cyclotomic factors of $F$. For each prime $\ell\mid p$ put
$P_\ell=\ell^{v_\ell(p)}$. For any two primes $\ell,u\mid p$,
some $j\in\mathcal D$ is divisible by both $P_\ell$ and $P_u$.
The primes may be equal.
For an integer $t\ge2$ put
$c=\#\{\ell\mid p:\ell\text{ prime},\ \varphi(P_\ell)>t\}$.
Then
\begin{equation}\label{eq:pair}
 c(c-1)(t+1)^2\le2m,\qquad p\le\Lambda(2t)(2m)^c.
\end{equation}
In particular,
\begin{equation}\label{eq:fourth}
 \log p\le8\sqrt{\sqrt{2m}\log(2m)} .
\end{equation}
\end{theorem}
\begin{proof}
If some pair were missed, each $j\in\mathcal D$ would divide
$p/\ell$ or $p/u$, since $j\mid p$. Thus
\[
 F\mid (Z^{p/\ell}-1)(Z^{p/u}-1),
\]
contrary to Lemma~\ref{lem:difference}. This argument allows
$\ell=u$.

Call a prime counted by $c$ large. If $j$ contains the full
powers of $s$ large primes, then
$\varphi(j)\ge(t+1)^s$ by multiplicativity.
This index accounts for at most $s(s-1)$ ordered pairs of
distinct large primes. For $s\ge2$,
$s(s-1)\le2\cdot3^{s-2}$ by induction. Thus
\[
 s(s-1)(t+1)^2\le2\varphi(j).
\]
Since $F\mid Z^p-1$, its distinct cyclotomic factors give
$\sum_{j\in\mathcal D}\varphi(j)=m$. Summing over $j$ proves the
first bound. Every large prime power is at most $2m$, and the product
of all the remaining prime powers divides $\Lambda(2t)$.
This gives the second bound.

Put $L=\log(2m)$, $V=\sqrt{2m}$, $W=\sqrt{VL}$ and
$t=\max(2,\floor{W/3})$. We have $L\le V$ by
$\log z\le\sqrt z$ for $z>0$, which follows from
$\log(\sqrt z/2)\le\sqrt z/2-1$. Hence $L\le W$.
By \eqref{eq:pair},
\[
 cL\le L+\frac{VL}{t+1}\le4W .
\]
If $t>2$, then $\log\Lambda(2t)\le12t\le4W$.
For $t=2$, use $\Lambda(4)=12\le2^4$ and $\log2\le W$.
This proves \eqref{eq:fourth}.
\end{proof}

\subsection{The arithmetic of a weighted period}

\begin{proposition}[Common weighted polynomial]\label{prop:weightedcycle}
Write $h=E_{a+p}-E_a$ for the number of even inputs in one
least period. The sequences $C,w^{(1)},w^{(0)}$ have the same
monic minimal polynomial $Z^aF$. With $m=\deg F$,
\begin{equation}\label{eq:valuation}
  1\le m\le p,\qquad p\mid hm.
\end{equation}
Both weighted ranks equal $a+m$ at every length at least $2(a+m)$.
In particular, if $\gcd(h,p)=1$, both equal $a+p$ from length
$2(a+p)$ on. If either weighted word passes the test of
Theorem~\ref{thm:recovery} at length $N$, the two ranks already
coincide at length $N$.
\end{proposition}
\begin{proof}
All three sequences are annihilated by $Z^a(Z^p-3^h)$.
There are both kinds of step on a cycle since one strictly
decreases and the other strictly increases a positive state.
Thus $0<h<p$ and neither $Z-1$ nor $Z-3$ divides the annihilator
just given. By \eqref{eq:modes}, an annihilator of either word,
multiplied by the corresponding linear factor, annihilates $C$.
The minimal polynomial of $C$ is coprime to that factor, so it
divides the original annihilator. The converse is immediate
from \eqref{eq:modes}.

We know $F\mid Z^p-3^h$, giving $m\le p$. In the notation of
Section~\ref{sec:periods}, $\delta^p=3^{hm}$ with $\delta\in\Q^*$.
Taking the $3$-adic valuation gives \eqref{eq:valuation}.
The rank assertions follow from Lemma~\ref{lem:extension}.
Indeed, when one word passes the finite test, its rank $k$ is
the common minimal degree $a+m$, and $N\ge2d\ge2k$.
\end{proof}

The divisibility in \eqref{eq:valuation} lets us use a linear
form in two logarithms with coefficients bounded by $m$ even
when $p$ is much larger. First we need a uniform reciprocal
sum. The proof uses a binary moment and a count in size bands,
as in the energy tail estimate for distinct odd-map inputs
in~\cite[Lemma~4.1]{Histories}. On a cycle we can shift all
positions without losing end terms.

\begin{lemma}[Reciprocals on one cycle]\label{lem:sum}
For the $p$ distinct states $y_i=n_{a+i}$ of a least period,
\[
 \sum_{i=0}^{p-1}\frac1{y_i}\le120 .
\]
\end{lemma}
\begin{proof}
Let $u_j(z)$ count odd inputs in the first $j$ steps from $z$.
For $0\le z<2^j$ we have
\begin{equation}\label{eq:moment}
 T^j(z)<3^{u_j(z)},\qquad
 \sum_{z=0}^{2^j-1}2^{u_j(z)}=3^j,
\end{equation}
where $T$ is the shortcut map in \eqref{eq:map}, extended to
all integers by parity. Indeed $z-2^j$ has the same first $j$
bits as $z$ and stays negative, giving the strict inequality.
For the sum, the two lifts $z,z+2^j$ have opposite next bits,
so passing from $j$ to $j+1$ multiplies the sum by three.

Let $N_l$ count the $y_i<2^l$. Shift all positions counted by
$N_{l+1}$ forward by $l+1$ steps modulo $p$. Their images are
distinct. Each image at least $2^l$ comes from a $z$ with
$2^l<3^{u_{l+1}(z)}$. For $u=u_{l+1}(z)$ this implies
$5l\le8u$ since $3^5<2^8$, and hence $2^u\ge(20/13)^l$
since $(20/13)^8\le2^5$. By \eqref{eq:moment} there are at
most $3(39/20)^l$ such sources. All other images are counted
by $N_l$. Therefore
\[
 \sum_{i=0}^{p-1}\frac1{y_i}
 \le \sum_{l\ge0}2^{-l}(N_{l+1}-N_l)
 \le 3\sum_{l\ge0}(39/40)^l=120 .
\]
\end{proof}

For comparison, Nikzad, Frinkle and Bagherzadeh~\cite{NFB}
bound the reciprocal sum over odd inputs by $1$ on a finite
shortcut path with distinct inputs all greater than $1$.
Their proof uses finite computations. The coarse bound above
also includes the cycle through $1$ and keeps the next estimate
independent of such computations.

\begin{theorem}[A bound at the weighted degree]\label{thm:weightedgap}
For the common weighted degree $m$ of
Proposition~\ref{prop:weightedcycle}, the number
$j=(p-h)m/p$ is an integer in $[0,m]$ and
\begin{equation}\label{eq:smallform}
 0<m\log2-j\log3\le\frac{40m}{p}.
\end{equation}
More generally \eqref{eq:smallform} holds for every positive
integer $m$ satisfying $p\mid hm$, with $j$ defined as above.
\end{theorem}
\begin{proof}
The divisibility makes $j$ integral.
Writing $y_i=n_{a+i}$, multiplication around the cycle gives
\[
 p\log2-(p-h)\log3
   =\sum_{\substack{0\le i<p\\y_i\ {\rm odd}}}
        \log\left(1+\frac1{3y_i}\right).
\]
The sum is positive and is at most $40$ by
Lemma~\ref{lem:sum}. Multiply by $m/p$.
\end{proof}

The identity around the cycle is classical. For another use of
it with the same logarithmic estimate see
Weaver~\cite[Section~1, (1)]{OddHeights}. Faulconer~\cite{Faulconer}
bounds the total logarithmic gap of all additional positive
integer cycles using a computational verification range.
For sums over rational cycles of a fixed denominator see
lean\_assurance\_lab~\cite[Theorem~1]{Rational}.
Here the point of the factor $m/p$ is that in \eqref{eq:smallform}
the height of the linear form can be taken to be the degree
obtained from a weighted word.

\begin{corollary}[Polynomial bound for weighted words]\label{cor:polynomial}
For all sufficiently large $m$ in
Theorem~\ref{thm:weightedgap},
\[
 p<40m^{5.116201}.
\]
\end{corollary}
\begin{proof}
Bondareva, Luchin and Salikhov~\cite[Theorem~1, p.~18]{BLS}
prove that for integers $u,v,w$ and sufficiently large
$H=\max(|u|,|v|)$,
\[
 |u\log2+v\log3+w|> H^{-4.116201}.
\]
Take $(u,v,w)=(m,-j,0)$ and apply \eqref{eq:smallform}.
\end{proof}

No numerical threshold for this corollary is used or asserted.
The bounds \eqref{eq:return}, \eqref{eq:deadline},
\eqref{eq:fourth} and \eqref{eq:smallform} are available with
the stated finite hypotheses alone.

\emph{Dependence on the least state.}
On a cycle of least period $p$ with $h$ even inputs, put
$u=\min_{0\le i<p}y_i$ and $l_0=\floor{\lgd u}$.
In the proof of Lemma~\ref{lem:sum} the bands with $l<l_0$ are
empty. Starting the geometric sum at $l_0$ gives
\[
 \sum_{i=0}^{p-1}\frac1{y_i}
 \le 3\sum_{l\ge l_0}(39/40)^l=120(39/40)^{l_0}.
\]
Consequently, for every positive integer $m$ with $p\mid hm$
and $j=(p-h)m/p$, multiplying around the cycle as in
Theorem~\ref{thm:weightedgap} gives
\[
 0<m\log2-j\log3\le \frac{40m}{p}(39/40)^{l_0}.
\]
These two estimates use only the finite arguments above.
With the logarithmic estimate used in
Corollary~\ref{cor:polynomial}, we obtain
$p<40m^{5.116201}(39/40)^{l_0}$ for all sufficiently large $m$,
with the same threshold.

\section{How long can a finite relation persist?}\label{sec:limits}

We first examine the initial size condition. The example of
$2^N-1$ and the rank of its all-odd prefix appears in
cassian\_mahler~\cite[Section~6, Theorem~4(2)]{Analytic}.
We include the endpoint after the last odd input, record the
weighted rank and give the exact criterion for state rank one.

\begin{proposition}[Small ranks from a single branch]\label{prop:allodd}
For every $N\ge2$ one has $h_N=1$ if and only if $2^N\mid x$.
At $x=2^N$ the least pair is $(a,p)=(N-1,2)$.
For $N\ge1$ and $x=2^N-1$ the first $N+1$ states are strictly
increasing, $h_N=\min(N,2)$ and $r_N(w^{(0)})=0$.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:profile} and positivity, rank one means that
all $N$ successive ratios $n_{i+1}/n_i$ are equal. If the first
input were odd, the ratio would be greater than one. The second
input would also be odd and strictly larger, giving a smaller
ratio $3/2+1/(2n_1)$. Hence the common ratio is $1/2$, which
means exactly $2^N\mid x$. For $x=2^N$ these divisions lead
through $2$ to $1$, followed by the first repetition of $2$.

For $x=2^N-1$, induction gives $n_i+1=2^{N-i}3^i$ for
$0\le i\le N$. All $N$ inputs are odd, so the even word is
zero. For $N\ge2$ the states satisfy the width-two relation
$(Z-1)(2Z-3)$, and the rank-one criterion excludes any smaller
rank. For $N=1$ the central matrix has one nonzero column.
\end{proof}

For $d=1$ the state size condition reads $2^N>x+1$. For $N\ge2$
the least start producing rank one has $x+1=2^N+1$ and first
repetition at $N+1$. Thus there is no return bound in terms of rank alone.
We next vary the start to exhibit an interval of constant rank
whose length is quadratic in that rank.

\begin{theorem}[A delayed increase in rank]\label{thm:barrier}
For each integer $s\ge4$ put
\[
 d=4s,\qquad L=2\big(s(s+1)-1\big)=d(d+4)/8-2 .
\]
There exists a positive integer $x$ whose odd word $w=w^{(1)}$
satisfies
\[
 r_J(w)=d\quad(2d\le J\le L),\qquad r_{L+1}(w)=d+1 .
\]
The monic relation at width $d$ through length $L$ is
\begin{equation}\label{eq:rule}
 R(Z)=\frac{(Z^{2s}-3^s)(Z^{2(s+1)}-3^{s+1})}{Z^2-3}.
\end{equation}
\end{theorem}
\begin{proof}
Put $q=s+1$, $\epsilon_b(j)=\one_{b\mid j+1}$ and
$f_j=\epsilon_s(j)+\epsilon_q(j)$. Define the infinite
rational sequence $v$ by
\begin{equation}\label{eq:blocks}
 v_{2j}=3^j f_j,\qquad v_{2j+1}=3^{j+1}(1-f_j).
\end{equation}
For $j<sq-1$ we have $f_j=0$ or $1$, since $s,q$ are coprime.
Take the two-bit block $01$ in the first case and $10$ in the
second. Each block has one even input, so its initial weight
is $3^j$ and its odd word is exactly \eqref{eq:blocks}.
Choose a positive start realizing these $L$ bits by parity coding.
At $j=sq-1$ both indicators are one and $v_L=2\cdot3^{sq-1}$.
This cannot be the next term of any odd word, whose nonzero
terms are odd.

\paragraph{The order of the model sequence.}
Write $A_b=Z^{2b}-3^b$ and $M=Z^2-3$. For $b=s,q$ define
$u^{(b)}$ by \eqref{eq:blocks} with $f_j$ replaced by
$\epsilon_b(j)$ and the constant $1$ in the odd position
replaced by $c_b$, where $c_s=1$, $c_q=0$.
Then $v=u^{(s)}+u^{(q)}$ and $A_b$ annihilates $u^{(b)}$.
Since $M$ divides both $A_b$ and
\begin{equation}\label{eq:bridge}
 A_q-Z^2 A_s=3^s M,
\end{equation}
their monic least common multiple is $R$ of degree $4s$.
In particular $R(S)v=0$.

Let $Q$ annihilate $v$. First $M\mid Q$. Otherwise the
irreducibility of $M$ over $\Q$ gives polynomials $H,K$ with
$HM+KQ=1$. Thus $z=H(S)v$ satisfies
\[
 z_{2j+2}=3z_{2j}+v_{2j}.
\]
The added terms are nonnegative and some are positive for
$0\le j<sq$. Hence $z_{2sq}>3^{sq}z_0$, whereas $A_{sq}$
annihilates $v$ and therefore $z$.

Now $Q(S)u^{(s)}=-Q(S)u^{(q)}$ is annihilated by both $A_s$
and $A_q$, hence by $M$ in view of \eqref{eq:bridge}.
So $MQ$ annihilates each $u^{(b)}$. To read off the order,
let $z^{(b)}_{2j}=0$, $z^{(b)}_{2j+1}=3^j\epsilon_b(j)$.
Its minimal polynomial is $A_b$, since $A_b$ annihilates it
and its first nonzero term is at index $2b-1$.
We have
\[
 u^{(b)}=(S-3)z^{(b)}+v^{(b)},\qquad
 v^{(b)}_{2j}=0,\quad v^{(b)}_{2j+1}=3^{j+1}c_b .
\]
The last sequence is annihilated by $M$. Consequently
$A_b\mid MQ(Z-3)$. Since $A_b(3)\ne0$, this gives
$A_b\mid MQ\mid Q^2$. Each $A_b$ is squarefree, so both divide
$Q$. This proves minimality of $R$.

\paragraph{The first failed equation.}
Since $L\ge2d$, Lemma~\ref{lem:extension} gives the stated
ranks through length $L$ and the uniqueness of the monic
width-$d$ relation there. At length $L+1$ any width-$d$
relation must still be a scalar multiple of $R$.
Its last equation fails, since $R$ is monic and $w_L\ne v_L$.
The same polynomial at width $d+1$, padded by a final zero,
retains all the valid equations. Lemma~\ref{lem:profile} now
gives rank exactly $d+1$.
\end{proof}

In particular, no function $f(d)=o(d^2)$ makes the implication
\[
 r_L(w^{(1)})=d,\quad L\ge f(d)
 \quad\Longrightarrow\quad r_J(w^{(1)})=d\ \text{for every }J\ge L
\]
valid for all positive starts. Theorem~\ref{thm:barrier} leaves
open the best length when a bound on the start is imposed at the
same time, as well as the corresponding question for consecutive
states.

\section*{Formal verification and reproducibility}

The Lean~4 project covers the 25 numbered results and the worked
example for $x=3$. It uses integer states and rational matrices.
The width of a finite relation and the degree of its polynomial
are separate arguments. The file \texttt{Interfaces.lean} derives
the return bound in the abstract from the two inequalities on
$N$ and $x$.

In the namespace \texttt{CollatzRank}, the theorem
\texttt{state\_return\_data} gives Theorem~\ref{thm:recovery}
for consecutive states. The theorem \texttt{table\_return\_data}
does the same for either weighted word.
Given a monic kernel polynomial at width $k$,
\texttt{readReturn} removes the zero root and tests polynomial
remainders at successive prime divisions.
The theorem \texttt{ReturnData.readReturn\_correct} identifies
the output with the least pair $(a,p)$. The definition is
noncomputable in Lean. The script \texttt{checks/examples.py}
implements the procedure independently over the rationals.

For Corollary~\ref{cor:gap} the limit inferior is taken in the
extended nonnegative reals. The declarations \texttt{sampled\_peak}
and \texttt{sampled\_full\_peak} give the two integer bounds
in Theorem~\ref{thm:sample}. The theorem
\texttt{difference\_least\_period} gives the least positive period
of each nontrivial shift difference. The declaration
\texttt{state\_period\_cost}
includes the logarithmic bound for states.

Among the numbered results, only Corollary~\ref{cor:polynomial}
takes an external theorem as a hypothesis. The theorem
\texttt{weighted\_polynomial} assumes \texttt{BLS}, the logarithmic
estimate of Bondareva, Luchin and Salikhov~\cite{BLS}.
Under this hypothesis the proof gives a threshold independent
of the cycle. The refinement involving the least state after
Corollary~\ref{cor:polynomial} is proved only in the text.

The project uses Lean~4.36.0 and Mathlib~v4.36.0.
The file \texttt{verification.md} links each numbered result to
its proofs. Build and audit commands are in \texttt{README.md}.
The audit permits only \texttt{propext}, \texttt{Classical.choice}
and \texttt{Quot.sound}. A separate check identifies the use of
\texttt{BLS} in theorem statements, since an explicit hypothesis
does not appear in an axiom report. Matching the formal statements
to the paper still requires human judgment. The script
\texttt{checks/examples.py} also reproduces the determinants
for $x=3$ and checks small
instances of the constructions. The proofs use no output from
these computations.

\section*{Use of artificial intelligence}

Yakun Wang initiated and directed this project. Drawing inspiration
from the constructions of the hyperreal and surreal numbers, the
author proposed retaining information about the arithmetic history
of an integer under Collatz iteration. He also asked how the
divisibility conditions on many iterates of a single integer could
be combined in a smaller object. In particular, he proposed
investigating determinants.

The results on finite Hankel rank, orbit peaks and return times
emerged primarily through iterative discussions between the author
and OpenAI's GPT-6.3, drawing in part on earlier material generated
by GPT-6.2. The models substantially developed these ideas, worked
out and drafted the mathematical proofs, formalized the results in
Lean, and prepared and revised the manuscript. All 25 numbered
mathematical results have been formally verified in Lean. For
Corollary 8.6 alone, the verification is conditional on a theorem of
Bondareva, Luchin and Salikhov on linear forms in logarithms. The
author does not claim to have independently checked every step of
the informal proofs.

\end{document}